\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks,pdfauthor={Lin Tao},pdftitle={Physical preparation midpoints and the shared-randomness cost of real quantum simulation}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dt}{d_{\rm tr}}
\newcommand{\eps}{\varepsilon}
\title{Physical preparation midpoints and the shared-randomness cost of real quantum simulation}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}\maketitle
\begin{abstract}
We quantify the resources needed to reproduce a finite prepare-and-measure identity table when antipodal preparation mixtures are physically equal, not merely indistinguishable in the tested measurements. For the six Pauli preparations, real dimension three suffices without this midpoint condition but dimension four is necessary with it in the absence of shared randomness. We prove an explicit robust exclusion of real dimension three. With a discrete input-independent shared seed and midpoint equality conditioned on each seed, real dimensions two and three require exactly $\lceil n/2\rceil$ seed values for the $n$-axis identity table. The minimum Shannon entropy is $\log(n/2)$ for even $n$ and $\log n-(1-1/n)\log2$ for odd $n$, attained by a real Fourier construction. A classical bit requires four equiprobable relative sign labels for the Pauli table, whereas a complex qubit or real four-dimensional carrier requires no seed. The sharp entropy thresholds persist in the joint small-noise and small-midpoint-error limit. These are calibrated resource comparisons, not an unconditional test of real against complex quantum theory.
\end{abstract}
\section{Physical contract}
Dimension witnesses depend on whether preparation and measurement devices share additional resources \cite{gallego,devicente}; realification of complex quantum systems is known \cite{mckague}. Related real-versus-complex dimension tests \cite{batle,drotos} make it important to separate underlying dimension from physical preparation relations. We ask how much shared randomness compensates for small real carrier dimension in an independently stipulated midpoint relation.

Fix $n\ge2$. The preparator receives $(i,s)$, $0\le i<n$, $s\in\{\pm1\}$, and sends one carrier; the receiver receives $0\le j<n$ and has two outcomes. The target is
\begin{equation}\label{target} p_*(+|i,s,j)=(1+s\delta_{ij})/2,\qquad p_*(-|i,s,j)=1-p_*(+|i,s,j).\end{equation}
Real $D$-dimensional states $\rho_i^s$ are real symmetric, positive and trace one, and effects $0\le E_j\le I$ satisfy $p(+|i,s,j)=\Tr E_j\rho_i^s$. For $n=3$ the complex qubit realizes \eqref{target} by its Pauli axes; for other $n$ this is just an identity-contrast table, not a claim about more qubit axes. We assume an actual physical midpoint $\tau$ satisfying
\begin{equation}\label{mid}\dt((\rho_i^++\rho_i^-)/2,\tau)\le\eps,\qquad \dt(B,C)=\tfrac12\|B-C\|_1 .\end{equation}
The probability error $\delta$ is the maximum absolute entry difference from \eqref{target}; deterministic measurement uncertainty must be included in it. The midpoint tolerance is independently calibrated, not inferred from tested probabilities.

In the seed variant a discrete finite or countably supported common label $r$, with weights $w_r>0$, $\sum_r w_r=1$, independent of all inputs, is available to both devices. They may condition states/effects on it and the probabilities are averaged. Equation \eqref{mid} is required for each seed with a possibly seed-dependent $\tau_r$, uniformly in $i,r$. At $\eps=0$ this exactly says that the midpoint of the combined carrier and classical flag (blocks $w_r\tau_r$) is physically independent of $i$. We count support and Shannon entropy $H(w)=-\sum_r w_r\log w_r$ in nats, possibly infinite. No other shared system, input-dependent label, extra transmission, or postselection is allowed. These are discrete seed costs, not general quantum source mutual information or differential entropy.

\begin{theorem}\label{dim} For $n=3$ without shared seed the exact minimum real dimension is three without the physical midpoint restriction and four with it. With the restriction, $D\le3$ is impossible when $\delta\le10^{-7}$ and $\eps\le10^{-4}$. A valid real-three construction at $\eps=0$ attains noise error $(1-1/\sqrt2)/2$. No optimum for that noise constant is asserted.\end{theorem}
\begin{theorem}\label{seed} For all fixed $n\ge2$ with exact conditional physical midpoint, real dimensions two and three have simultaneous exact minimum seed support $\lceil n/2\rceil$ and entropy
\begin{equation}\label{entropy} H_{\min}=\begin{cases}\log(n/2),&n\text{ even},\\\log n-\frac{n-1}{n}\log2,&n\text{ odd}.\end{cases}\end{equation}
For $n=3$ a classical bit requires four seed values and entropy $\log4$, while a complex qubit or real four-dimensional carrier needs no seed. For any fixed $n$, the entropy infima converge to the exact values jointly as $(\delta,\eps)\to(0,0)$, even for arbitrary countable seed laws; the same support lower bounds hold for sufficiently small errors.\end{theorem}
\section{The conditional Gram reduction and exact dimension}
\begin{lemma}\label{gram} On a real carrier $D\le3$, exact common physical midpoint and perfect self-discrimination $\Tr E_i\rho_i^+=1$, $\Tr E_i\rho_i^-=0$ imply that $C_{ij}=\Tr E_j(\rho_i^+-\rho_i^-)$ is a positive unit-diagonal Gram matrix of rank at most two, with $p(+|i,s,j)=(1+sC_{ij})/2$. Conversely every such Gram is realized in real dimension two.\end{lemma}
\begin{proof} For positive $A,B$, $\Tr AB=0$ implies $B^{1/2}AB^{1/2}=0$, hence $A$ annihilates the support of $B$. Every pair then has orthogonal supports in the one and zero eigenspaces of its effect. Put $K=2\tau=\rho_i^++\rho_i^-$, trace two. Rank one is impossible. When $K$ has rank two, both endpoints are orthogonal unit projections on the common support, so $K=I$ there and the compressed $E_j$ equals $\rho_j^+$. With $Z=\operatorname{diag}(1,-1)$, $X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, one has
\begin{equation}\label{bloch}\rho_i^s=(I+s(v_{i1}Z+v_{i2}X))/2,\quad E_j=(I+v_{j1}Z+v_{j2}X)/2\end{equation}
for unit real planar vectors $v_i$. Hence $C_{ij}=v_i\cdot v_j$ and the asserted probabilities follow. This also proves the converse because $X,Z$ square to identity and anticommute.

When $K$ has rank three, one endpoint of each pair is a rank-one projector $R_i$ and the other has rank two. The former is on an eigenvector of $K$ at eigenvalue one. That eigenvalue is simple, since two such eigenvalues would exhaust the trace. Thus $R_i=R$ independent of $i$, and the other state is $K-R$. Write $e_i=+1$ if the plus state equals $R$, and $-1$ otherwise. Perfect discrimination and full support force $E_j=R$ or $I-R$ according to $e_j$. Hence $C_{ij}=e_i e_j$ with the claimed probabilities. This retains arbitrary mixed states and effects.\end{proof}
With $n=3$, exact target requires $C=I_3$, so the lemma excludes $D\le3$ when midpoint is enforced. Real four dimensions suffice: the symmetric matrices $A_1=X\otimes I,A_2=Z\otimes X,A_3=Z\otimes Z$ square to $I_4$, anticommute pairwise and have trace zero, $\Tr A_iA_j=4\delta_{ij}$. States $(I_4+sA_i)/4$ and effects $(I_4+A_j)/2$ give the target and midpoint $I_4/4$. Complex Pauli states and effects give dimension two. Equivalently standard realification $A\mapsto\left(\begin{smallmatrix}\Re A&-\Im A\\\Im A&\Re A\end{smallmatrix}\right)$ preserves products and adjoints, preserves probabilities using half the realified density and the realified effects, since the trace is doubled. This simulation principle is known \cite{mckague}.

Without midpoint restriction use three edges $(1,2),(2,3),(1,3)$ of a real-three basis, $M_{ab}=|a\rangle\langle b|+|b\rangle\langle a|$, $E_{ab}=(I+M_{ab})/2$, $\rho_{ab}^s=(e_a+se_b)(e_a+se_b)^T/2$. The matching $M$ expectation is $s$ and the other two are zero. The three physical midpoints differ with pairwise trace distance $1/2$, yet their tested midpoint probabilities coincide. In real dimension two, even without a lock, the trace-zero symmetric differences $B_i=(\rho_i^+-\rho_i^-)/2$ span dimension at most two, so $C_{ij}=\Tr(2E_j-I)B_i$ cannot have rank three. This proves the exact dimension switch and the need for an actual midpoint condition.
\section{Robust exclusion without a shared seed}
Embed $D\le3$ into dimension three by padding. Set $K=2\tau$, $K_i=\rho_i^++\rho_i^-$, so $\|K_i-K\|_1\le4\eps$. Let $P_i$ be the spectral projector of $E_i$ at eigenvalues $\ge1/2$. Then $\Tr(I-P_i)\rho_i^+\le2\delta$, $\Tr P_i\rho_i^-\le2\delta$. One of $P_i,I-P_i$ has rank one because neither is zero for $\delta<1/2$. Denote it $R_i=v_iv_i^T$, its matched state $\sigma_i$ and opposite state $\omega_i$. We get $\Tr R_i\sigma_i\ge1-2\delta$, $\Tr R_i\omega_i\le2\delta$. The pure-state two-dimensional projector difference formula, spectral decomposition and concavity of square root give $\dt(\sigma_i,R_i)\le\sqrt{2\delta}$; also $\omega_i^2\le\omega_i$. Consequently
\begin{equation}\label{residual}\|(K-I)v_i\|\le 3\sqrt{2\delta}+4\eps=:r .\end{equation}
Let $k_1\ge k_2\ge k_3\ge0$ be $K$'s eigenvalues, summing to two, and set $\gamma=1/64$. At the stated errors $r<\gamma/8$. If $k_3\ge\gamma$, an eigenvalue is within $r$ of one by \eqref{residual}, and only one since $\gamma>2r$. All other eigenvalues are $\le1+r-\gamma$. Its projector $R_*$ satisfies $\dt(R_i,R_*)\le r/(\gamma-r)<1/7$. Hence $\dt(\sigma_i,\sigma_j)\le2\sqrt{2\delta}+2/7<.287$. But for $i\ne j$, $E_i$ has expectation near zero or one on $\sigma_i$ and within $\delta$ of $1/2$ on $\sigma_j$, difference $\ge1/2-2\delta>.499$. This contradicts the trace-distance bound on effect expectations.

If $k_3<\gamma$, let $P$ project onto the top two eigenvectors. Since $\rho_i^s\le K_i$, $\Tr(I-P)\rho_i^s\le q_*:=\gamma+4\eps<1/60$. For a density $\rho$ with this weight $q$, $\|\rho-P\rho P\|_1\le2\sqrt q+q$ follows by expanding each pure state into the two orthogonal components and averaging by convexity. Put $\widehat B_i=PB_iP-\Tr(PB_iP)P/2$; the subtracted trace has magnitude $\le q_*$, hence $\|B_i-\widehat B_i\|_1\le2\sqrt{q_*}+2q_*$. The contrast from these traceless two-dimensional matrices has rank at most two. But its max-entry difference from $I_3$ is at most $2\delta+2\sqrt{q_*}+2q_*<1/3$, which gives operator norm difference less than one and invertibility, a contradiction.

An admissible noisy real-three example uses $\tau=\operatorname{diag}(1/2,1/4,1/4)$, $B_1=M_{12}/(2\sqrt2)$, $B_2=M_{13}/(2\sqrt2)$, $B_3=\operatorname{diag}(1/2,-1/4,-1/4)$, states $\tau\pm B_i$ and measurements $2E_j-I=M_{12},M_{13},\operatorname{diag}(1,-1,-1)$ respectively. Active blocks have determinant zero and nonnegative diagonals, so all states are positive and trace one. The measured offsets vanish and contrast is $\operatorname{diag}(1/\sqrt2,1/\sqrt2,1)$, giving error $(1-1/\sqrt2)/2$. This completes Theorem \ref{dim}.
\section{Sharp seed support and entropy}
In the exact averaged target, each seed must attain perfect self discrimination since the corresponding averaged probabilities equal zero and one. Lemma \ref{gram} applies at each seed. Thus $\sum_r w_rG_r=I_n$ where $G_r\succeq0$, unit diagonal and rank at most two. Conversely every such decomposition is realized by \eqref{bloch} including its full probability record. Positivity gives $w_r G_r\preceq I_n$. Since $\Tr G_r=n$ and rank is at most two, $\lambda_{\max}(G_r)\ge n/2$ and
\begin{equation}w_r\le2/n.\label{cap}\end{equation}
The support is at least $\lceil n/2\rceil$. A probability distribution with atom cap $q$ is majorized by the packed vector of $\lfloor1/q\rfloor$ atoms $q$ and a final residual if nonzero: the largest $j$ weights sum to at most $\min(jq,1)$. Shannon concavity implies the packed entropy is minimal. Countable laws obey this bound by aggregating a sufficiently small tail of mass at most $q$, which does not increase entropy; infinity is harmless. Taking $q=2/n$ gives \eqref{entropy}.

For attainment use each frequency $k=1,\ldots,\lfloor(n-1)/2\rfloor$ as a seed of weight $2/n$, with planar unit vectors $v_j^{(k)}=(\cos(2\pi kj/n),\sin(2\pi kj/n))$. For odd $n$ use a final constant direction $v_j=(1,0)$ of weight $1/n$; for even $n$ use a seed of weight $2/n$ with $v_j=(1,(-1)^j)/\sqrt2$. Each realizes the actual real states/effects of \eqref{bloch}, with midpoint $I/2$. The weighted Gram sum is the identity by pairing conjugate frequencies in
\[ n^{-1}\sum_{k=0}^{n-1}\exp(2\pi\mathrm{i} k(i-j)/n)=\delta_{ij}. \]
The complex exponential is only an algebraic verification of a real realization. Constant and Nyquist lines account for the remaining one or two modes. The law is precisely the packed law, attaining both minima. Embed the two-dimensional carrier into dimension three. For $n=3$ this is a trine with weight $2/3$ and a common direction with weight $1/3$.

A stochastic classical bit, with arbitrary conditional randomized encoders/decoders, must under perfect self discrimination send opposite deterministic symbols for each pair; the decoder distinguishes these symbols. Thus $C_{ij}=e_ie_j$ for signs $e_i$. With $n=3$ let $U=e_0e_1,V=e_0e_2$. The target forces $\mathbb E U=\mathbb E V=\mathbb E UV=0$, so $\Pr(U=a,V=b)=(1+a\mathbb E U+b\mathbb E V+ab\mathbb E UV)/4=1/4$. These are functions of the seed, giving $H(w)\ge H(U,V)=\log4$ and support at least four. Conversely take two fair signs $U,V$, $e=(1,U,V)$, send $se_i$, decode by multiplying with $e_j$. The conditional midpoint is the fair bit, and the entire table is exact. Dimension one cannot perfectly distinguish the two endpoints under any input-independent seed. Complex dimension two and real dimension four already obtain the table without seed, as above. See Table \ref{tab}.
\begin{table}[h]\centering
\setlength{\tabcolsep}{4pt}\begin{tabular}{lcc}\toprule Carrier & Minimum seed support & Minimum entropy (nats)\\\midrule Complex qubit or real dimension four & 1 & 0\\Real dimension two or three & 2 & $\log3-\tfrac23\log2$\\Classical bit & 4 & $\log4$\\\bottomrule\end{tabular}
\caption{Exact seed costs for the six-state table with physical midpoint equality. One seed value means no shared randomness.}\label{tab}\end{table}
\section{Joint small-error stability}
For fixed $n$ and $D=2$ or $3$, let $\mathcal A(\eps,\eta)$ be the compact space of single-seed state, effect and midpoint tuples with actual midpoint error at most $\eps$ and each of $2n$ self-discrimination deficits at most $\eta$. Let $\mathcal G_2$ be the compact set of unit-diagonal real positive semidefinite matrices of rank at most two. Write
\[\Omega(\eps,\eta)=\sup_{\mathcal A(\eps,\eta)}\inf_{G\in\mathcal G_2}\|C-G\|_{\max}.\]
Then $\Omega\to0$ jointly as $(\eps,\eta)\to(0,0)$. Otherwise compactness gives a converging subsequence of offending single-seed tuples, with exact limiting midpoint and self discrimination, whose contrast would be in the closed set $\mathcal G_2$ by Lemma \ref{gram}; contradiction. This step requires no bound on the number of seed values.

At averaged error $\delta>0$, the weighted mean of the maximum self deficit is at most $2n\delta$ because each of the $2n$ nonnegative deficits averages at most $\delta$. Seeds whose maximum exceeds $\sqrt\delta$ thus have total weight at most $2n\sqrt\delta$. Select a nearest Gram $G_r$ on every good seed, and an arbitrary one on bad seeds (entrywise error at most two). With $S=\sum_r w_rG_r$ this yields
\[\|S-I_n\|_{\max}\le b:=2\delta+\Omega(\eps,\sqrt\delta)+4n\sqrt\delta,\qquad \|S-I_n\|_{\rm op}\le nb.\]
For $\delta=0$, take $b=\Omega(\eps,0)$. The series converge absolutely in finite dimension. Since $w_rG_r\preceq S\preceq(1+nb)I_n$, all weights now satisfy $w_r\le q:=\min(1,2(1+nb)/n)$. The packed-law entropy lower at $q$ tends continuously to \eqref{entropy} (including integer-cap transitions since $x\log x\to0$). The exact law is feasible at all tolerances. Also, when $\lceil n/2\rceil>1$, eventually $(\lceil n/2\rceil-1)q<1$, so the exact support lower applies. For $n=2$ the latter is trivial.

In the classical-bit tuple space, the identical compactness argument for stochastic encoders/effects applies to distance from the finite set of sign-product matrices, using exact self discrimination alone. The good/bad selection assigns a sign product to each seed with average within $o(1)$ of $I_3$. Its relative signs $U,V$ have all three means $o(1)$ and hence four probabilities tending to $1/4$. Thus $H(w)\ge H(U,V)\ge\log4-o(1)$, and all four cells eventually positive require four atoms. Exact attainment gives the upper. This proves Theorem \ref{seed}, including arbitrary countable laws; no optimal finite noise modulus is claimed.
\section{Scope and comparison}
Classical and quantum dimension-witness formalisms \cite{gallego,devicente} treat shared randomness as a major resource; here we quantify its precise Shannon cost, rather than only convex-hull membership, with a genuine conditional physical midpoint. Known real simulation \cite{mckague} and real/complex dimension and self-testing tests with different contracts \cite{batle,drotos} are not contradicted. A common label may reside in a separate classical register, whose resources must genuinely be counted. The no-lock three-dimensional example demonstrates that equality of merely tested midpoints is insufficient even at exact data. No universal physical-law verdict, source mutual information, responsive labels, quantum shared resource, device-independent calibration, multipartite simulation, or experimental hardware claim follows. The companion standalone checks are diagnostics of finite Gram sums, positive constructions and exact constants; the proofs are analytic and self-contained.
\paragraph{Use of AI.} This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research and manuscript preparation.
\end{document}